\documentclass[11pt,a4paper,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,amsthm}
\usepackage[expansion=true,protrusion=true]{microtype}
\usepackage[inner=26mm,outer=26mm,top=26.7mm,bottom=28.7mm,headheight=22.2pt,headsep=6.6mm,footskip=7.3mm]{geometry}
\usepackage{xcolor,booktabs,fancyhdr,titlesec}
\usepackage{hyperref}
\definecolor{ink}{HTML}{172432}
\definecolor{navy}{HTML}{183653}
\definecolor{teal}{HTML}{006B61}
\definecolor{ruleblue}{HTML}{8299A8}
\hypersetup{colorlinks=true,urlcolor=teal,linkcolor=teal,citecolor=teal,
  pdftitle={Quantitative bounds for Erdős problem 611},
  pdfsubject={Small transversals for large maximal cliques. Revised December 27, 2026},
  pdfauthor={Adam Henriksson},pdfdisplaydoctitle=true,bookmarksnumbered=true}
\newcommand{\running}{\sffamily\small\color{navy}Quantitative bounds for Erd\H os problem 611}
\newcommand{\pnumber}{\sffamily\small\color{teal}\thepage}
\renewcommand{\headrulewidth}{.36pt}
\renewcommand{\headrule}{\vskip1.2pt\nointerlineskip\hbox to\headwidth{\color{ruleblue}\leaders\hrule height \headrulewidth\hfill}}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\pnumber}\renewcommand{\headrulewidth}{0pt}}
\fancypagestyle{contact}{\fancyhf{}\fancyhead[LE,RO]{\pnumber}\fancyhead[LO,RE]{\running}%
  \fancyfoot[L]{{\sffamily\fontsize{7.1}{8.5}\selectfont\color{navy}adam@airxiv.io}}}
\titleformat{\section}{\normalfont\sffamily\Large\bfseries\color{navy}}{\thesection.}{.62em}{}
\titlespacing*{\section}{0pt}{15pt plus 3pt minus 2pt}{7pt plus 1pt minus 1pt}
\newcommand{\defi}{\mathcal D}
\newcommand{\tC}{\tau_C}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\cl}[1]{\lceil #1\rceil}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\markit}[1]{\par\addvspace{5pt}\noindent{\color{navy}\bfseries #1}\enspace\ignorespaces}
\newcommand{\fn}[1]{{\fontsize{9.5}{11}\selectfont\texttt{#1}}}
\newtheoremstyle{front}{7pt plus 1pt minus 1pt}{6pt plus 1pt minus 1pt}{\normalfont}{}{\bfseries\color{navy}}{.}{.45em}{}
\theoremstyle{front}
\newtheorem{thm}{Theorem}
\newtheorem{lem}{Lemma}
\newtheorem{cor}{Corollary}
\newcommand{\opening}{%
  \thispagestyle{first}
  \vspace*{-2.3pt}
  \begingroup\centering
  {\microtypesetup{expansion=false,protrusion=false}\sffamily\bfseries\fontsize{17.065}{21}\selectfont\color{navy}%
    Quantitative bounds for Erd\H os problem 611\\
    {\mdseries\fontsize{14.35}{18}\selectfont Small transversals for large maximal cliques}\par}
  \vspace{14pt}
  {\fontsize{12.2}{14.3}\selectfont\color{navy}Adam Henriksson\par}
  \vspace{2.3pt}
  {\sffamily\small\color{teal}Revised December 27, 2026\par}
  \endgroup
  \vspace{22.4pt}}
\AtBeginDocument{\color{ink}
  \setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}
  \setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}
  \setlength{\abovedisplayshortskip}{3pt plus 2pt}
  \setlength{\belowdisplayshortskip}{4pt plus 2pt minus 1pt}}
\begin{document}
\opening

{\fontsize{10.75}{13.28}\selectfont
\noindent\textbf{\color{navy}Abstract.}
How large must every maximal clique of an $n$-vertex graph be to ensure that a set of at most $s$ vertices meets them all? For each fixed positive integer $s$ we show that the threshold is $n-(2s+o(1))\sqrt n$. Let $k_c(n)$ be the corresponding threshold when the set must have fewer than $(1-c)n$ vertices. We prove that $k_c(n)=c^{2+o(1)}n$ as $c$ tends to zero and $n$ grows sufficiently fast. In particular, $k_c(n)=n^{1-2\theta+o(1)}$ for $c=n^{-\theta}$ and $0<\theta<1/2$. For each fixed $0<c<1$ we also obtain an upper bound with coefficient strictly less than $c^2$. We present a computer-assisted proof, verified in Lean. The results have not been independently reviewed.\par}
\vspace{7pt}

\section{Introduction}\label{intro}
Erd\H os, Gallai and Tuza \cite[Problem~2]{egt} asked how the minimum size of a maximal clique affects the number of vertices needed to meet all maximal cliques. We consider the two questions in Erd\H os problem~611 \cite{bloom}.

Let $G$ be a finite simple graph on $n\ge1$ vertices. A clique is maximal if no vertex can be added to it. Write $q(G)$ for the least size of a maximal clique. A \emph{clique transversal} meets every maximal clique of size at least two. Write $\tC(G)$ for the minimum size of a transversal. An isolated vertex gives $q(G)=1$ but need not belong to a transversal.

The first question is whether $q(G)\ge\alpha n$, for fixed $0<\alpha<1$, implies $\tC(G)=o(n)$. The answer is negative even for $\alpha$ arbitrarily close to one \cite{dense}. How large must $q(G)$ be to ensure $\tC(G)\le s$? For $s=1$, the note added in proof \cite[p.~288]{egt} records the sharp common-vertex bound obtained by Erd\H os, Gallai and Tuza with Bollob\'as. Put $D(G)=n-q(G)$.

\begin{thm}\label{fixed}
For each fixed integer $s\ge1$,
\[
 \defi_s(n):=\min_{\substack{|V(G)|=n\\ \tC(G)>s}}D(G)
       =(2s+o(1))\sqrt n .
\]
More generally, $\defi_s(n)/(2s\sqrt n)\to 1$ for every sequence of positive integers $s=s(n)$ with $s^2\log(s+1)=o(\log n)$. The minimum exists for all sufficiently large $n$.
\end{thm}

When the minimum exists, the least integer $k$ for which $q(G)\ge k$ implies $\tC(G)\le s$ is $n-\defi_s(n)+1$.

The second question asks for the least nonnegative integer $k_c(n)$ such that $q(G)\ge k_c(n)$ implies $\tC(G)<(1-c)n$ for every graph of order $n$.

\begin{thm}\label{prop}
For $0<c<1$,
\[
  0<\liminf_{n\to\infty}\frac{k_c(n)}n
  \le\limsup_{n\to\infty}\frac{k_c(n)}n
  \le U(c):=\frac{2c^2}{1-c+\sqrt{(1-c)^2+4c(3-2c)}}<c^2 .
\]
In fact $k_c(n)\le U(c)n+4$ for $n\ge1$. Write $L=\log(1/c)$. For $L\ge1$ and $\varepsilon>0$ put
\[
      T_\varepsilon(L)=\exp\!\left(2L+(2+\varepsilon)\sqrt{2L\log L}\right).
\]
For all sufficiently large $L$ and every $n\ge T_\varepsilon(L)$ one has $k_c(n)>n/T_\varepsilon(L)$.
\end{thm}

All logarithms are natural. Corollary~\ref{moving} treats the case where $c$ tends to zero with $n$.

\section{Earlier results and the starting graph}\label{prior}
The inequality $\tC(G)<(1-c)n$ is strict. For instance, if $c=1/2$ and $n$ is even, a graph with $\tC(G)=n/2$ forces $k_c(n)>q(G)$. For fixed $c$ and all sufficiently large $n$, Erd\H os, Gallai and Tuza \cite[Theorem~2]{egt} give $k_c(n)\le\lfloor c^2n\rfloor+2$. Indeed, take $k=\lfloor c^2n\rfloor+1$ in their bound $\tC(G)\le n-\sqrt{kn}$ for graphs with $q(G)>k$. Then $\sqrt{kn}>cn$, and their hypotheses $n\ge k+2$ and $G\ne C_5$ hold for large $n$.

The first version of this paper \cite[Theorems~1 and~2]{vone}, dated 8~December 2026, gives a bipartite construction answering the first question and proves $k_c(n)=\Theta_c(n)$ for fixed $c$. The companion paper \cite[Theorem~1]{dense} treats every fixed clique density. For each $0<\alpha<1$ there is a constant $b_\alpha>0$ such that, for every sufficiently large $n$, some graph $G$ of order $n$ satisfies
\[
             q(G)\ge\alpha n,\qquad \tC(G)\ge b_\alpha n.
\]
In the complement, the first question concerns sets meeting all maximal independent sets \cite[Conjecture~1.1]{ch}. Cooper and Hollars also ask about \emph{maximum} independent sets \cite[Conjecture~1.2]{ch}, those of largest cardinality.

\markit{The starting graph.}
For the lower bound in Theorem~\ref{prop} we use the following fact. There are an integer $s_0\ge1$ and a constant $0<\lambda<1$ such that for every sufficiently large $m$ there is a graph $H$ whose vertices can be partitioned into $s_0$ independent classes of size $m$. Every maximal independent set of $H$ has at least $\lambda m$ vertices, and every set meeting all maximal independent sets also has at least $\lambda m$ vertices.

By \cite[Theorem~1]{vone} we may take $s_0=2$ and use the smaller of the two constants there. The Lean proof uses Hong's formalization \cite{hong} of the multipartite construction of Davis \cite{dav} at density $1/2$. This gives the two bounds for a graph on $m$ vertices partitioned into at most $s_0$ independent classes, for some fixed $s_0$ and $\lambda$. Split classes if necessary to obtain $s_0$ nonempty classes. Enlarge each class to size $m$ by duplicating vertices, with each copy having the same neighbours as the original. A maximal independent set contains either all or none of the copies of each vertex. Identifying copies gives a maximal independent set of the original graph, and every such set lifts. Thus the least size of a maximal independent set cannot decrease, and the least size of a set meeting all of them is unchanged.

Sections~\ref{hubs} and~\ref{prices} prove Theorem~\ref{fixed}. Section~\ref{up} gives the upper bound in Theorem~\ref{prop}. We use $H$ only in Sections~\ref{lowersection}--\ref{parameters}.

\section{A graph with no transversal of size \texorpdfstring{$s$}{s}}\label{hubs}
For fixed $s$, the asymptotic formula in Theorem~\ref{fixed} also appears in a note posted by Ivaj on 22~December 2026 \cite[Section~1, Corollary]{ivaj}. The upper bound on $\defi_s(n)$ follows from a variant of 21ybv's rook construction \cite{ybv}.

Let $s\ge1$, $r>s$ and $b>s$ be integers with $sr\le n\le rb$. Arrange $sr$ vertices, called hubs, in $s$ rows and $r$ columns. Assign each of the remaining $n-sr$ vertices, called leaves, to a column, with at most $b-s$ leaves per column. This is possible since $n-sr\le r(b-s)$.

The leaves form a clique. Two hubs are adjacent if and only if they belong to different rows. Join each leaf to all the hubs outside its column.

A maximal clique contains at most one hub from each row. If it contains $j$ hubs, every leaf outside their columns belongs to the clique, since otherwise we could add it. Thus the clique omits $sr-j$ hubs and at most $j(b-s)$ leaves. Since $j\le s$ and $b-s\ge1$, this gives
\begin{equation}\label{construct}
                D(G)\le s(r+b)-s(s+1).
\end{equation}

\newpage
\noindent Mark at most $s$ vertices. To find a maximal clique avoiding them, choose for each marked leaf a different row containing no marked hub. This is possible since at most one row is excluded per marked hub. In each chosen row take the hub in the column of the corresponding leaf. In each remaining row take any unmarked hub, which is possible since $r>s$. Add all the leaves in columns containing no chosen hub.

These vertices form a clique. It is maximal since every row is represented and every omitted leaf has a non-neighbour among the chosen hubs. It has at least two vertices if $s\ge2$ or $q(G)\ge2$.

For $\sqrt n\ge4s+3$ we may take $r=\cl{\sqrt n}$ and $b=\cl{n/r}$. If $n\le r(r-1)$ then $b=r-1$, and otherwise $b=r$. In the first case $2r-2<2\sqrt n\le2r-1$, and in the second $2r-1<2\sqrt n\le2r$. Thus $r+b=\cl{2\sqrt n}$. The bound in \eqref{construct} leaves at least two vertices in each maximal clique, so
\[
                   \defi_s(n)\le s\cl{2\sqrt n}-s(s+1).
\]
In fact, whenever there is a leaf and $q(G)\ge2$, the construction gives $\tC(G)=s+1$. A maximal clique omitting that leaf must contain a hub in its column. The leaf and the $s$ hubs in the column therefore form a transversal.

\section{The lower bound on the deficit}\label{prices}
To see why the factor $s$ is necessary, consider two maximal cliques with a large intersection. If a third maximal clique misses a vertex of the intersection, it contains a non-neighbour of that vertex outside both cliques. We count how many vertices of the intersection can be missed in this way.

\begin{thm}\label{price}
Suppose $\tC(G)>s$, where $s\ge1$ is an integer. For an integer $b\ge1$ put
\[
  K=s^2,\qquad M=(bK+1)^K(K+1)^{2K+s}.
\]
Then, with $D=D(G)$,
\begin{equation}\label{fixedfinite}
             n\le \frac{b+1}{4bK}D^2+(MK+2)D .
\end{equation}
\end{thm}

\noindent\emph{Proof.}
Fix a maximal clique $X$ of size at least two and choose a maximal clique $Y$ for which $L=|X\setminus Y|$ is as large as possible. Put $A=X\cap Y$ and $Z=V(G)\setminus(X\cup Y)$. Then
\[
 |A|\ge n-2D,\qquad |Z|+L\le D,\qquad |A\setminus C|\le L
 \quad\text{for every maximal clique }C.
\]
Indeed, $Z$ and $X\setminus Y$ partition the complement of $Y$, and $|A\setminus C|\le |X\setminus C|$. Since no single vertex is a transversal, $L>0$.

For $y\in Z$ put $F_y=\{x\in A:x\not\sim y\}$. Extending $y$ to a maximal clique gives $|F_y|\le L$. Conversely, if a maximal clique $C$ misses $x\in A$, some $y\in C$ is nonadjacent to $x$. As $x$ belongs to both $X$ and $Y$, this $y$ belongs to $Z$.

\markit{Choice of vertices.}
Assume for a contradiction that
\begin{equation}\label{many}
           |A|>MKL+\frac{(b+1)L|Z|}{bK}.
\end{equation}
Start with $P=A$. For each $y\in Z$ let $f_y=|P\cap F_y|$. If $f_y>0$, assign the weight $p_y=\cl{bL/f_y}$ to each vertex of $P\cap F_y$. Since $f_y\le L$,
\[
              b\le p_y,\qquad bL\le p_y f_y\le (b+1)L,
\]
so the total weight, summed over all $y$, is at most $(b+1)L|Z|$. The reciprocal weights will let us apply Cauchy--Schwarz to the sizes of $s$ disjoint sets.

As long as $|P|>(b+1)L|Z|/(bK)$, some $x\in P$ has total weight less than $bK$. For each $y$ with $x\in F_y$ record $y$, $P\cap F_y$ and $p_y$ in a separate column of a row of length $K$. Fewer than $K$ columns are occupied, since each contributes at least $b$. Give the empty entries weight zero. Delete the union of the recorded sets from $P$ and repeat, recalculating the weights.

Some maximal clique misses $x$, so at least one set is recorded and $x$ is deleted. At most $KL$ vertices are deleted at a time. Thus \eqref{many} allows us to form $M$ rows. Sets recorded in different rows are disjoint, although sets in the same row may overlap.

\markit{A Ramsey bound.}
We use the following elementary estimate for the finite Ramsey theorem \cite{ram}. Colour the pairs of a set with $a\ge2$ colours, and let $d_1,\ldots,d_a$ be nonnegative integers. With at least $a^{\sum d_i}$ points there is a set of $d_i+1$ points all of whose pairs have colour $i$, for some $i$. To see this, induct on $\sum d_i$. If some $d_i$ is zero, a singleton suffices. Otherwise fix a point. At least $\cl{(a^{\sum d_i}-1)/a}=a^{\sum d_i-1}$ of the other points are joined to it in the same colour. Decrease the corresponding $d_i$ by one and apply induction to these points. If the set obtained has that colour, add back the fixed point.

\markit{Choice of rows.}
Each entry has integer weight between $0$ and $bK$. There are at most $(bK+1)^K$ weight vectors, so at least $(K+1)^{2K+s}$ rows have the same weight vector $(p_j)_{j=1}^K$. Restrict attention to these rows. For each pair of rows, look for a column $j$ in which both entries are occupied and the recorded vertices coincide or are adjacent. If such a column exists, give the pair colour $j$, choosing any one in case of a tie. Otherwise give it colour $K+1$.

Suppose all pairs of a set of at least two rows have colour $j\le K$. The vertices recorded in column $j$ of these rows lie in a clique, which we extend to a maximal clique $C$. The sets recorded in these entries are disjoint subsets of $A\setminus C$, each of size at least $bL/p_j$. Since $|A\setminus C|\le L$, there are at most $p_j/b$ rows in the set.

Take $d_j=1+\fl{p_j/b}$ for $1\le j\le K$ and $d_{K+1}=s-1$. Their sum is at most $2K+s$ since $\sum_j p_j<bK$. For $j\le K$ there cannot be $d_j+1$ rows with all pairs of colour $j$. This holds also for an empty column, which gives no pair of that colour. The Ramsey bound therefore gives $s$ rows all of whose pairs have colour $K+1$.

Since $\tC(G)>s$, some maximal clique $C$ misses all $s$ vertices $x$ selected in these rows. For each row, choose a vertex $y\in C\cap Z$ nonadjacent to its $x$. This $y$ was recorded in the row. The chosen entries lie in distinct columns, since two vertices in $C$ coincide or are adjacent and every pair of rows has colour $K+1$. The recorded sets are disjoint subsets of $A\setminus C$. If their sizes are $f_1,\ldots,f_s$, then $\sum_i f_i\le L$. By Cauchy--Schwarz,
\[
 bK>\sum_j p_j\ \ge\ bL\sum_{i=1}^{s}\frac1{f_i}
               \ \ge\ \frac{bLs^2}{\sum_i f_i}\ \ge\ bK .
\]
This contradiction proves that \eqref{many} fails. Now use $|A|\ge n-2D$, $L\le D$ and $4L|Z|\le(L+|Z|)^2\le D^2$ to obtain \eqref{fixedfinite}. \hfill$\square$

\markit{Proof of Theorem~\ref{fixed}.}
Fix $b$. Since $bK+1\le(s+1)^{b+2}$, $K+1\le(s+1)^2$ and $2K+s\le3K$,
\[
 M s^3\le(s+1)^{(b+11)K}\le n^{1/4}
\]
for all large $n$ under the hypothesis $s^2\log(s+1)=o(\log n)$. In particular $s=o(\sqrt n)$, so Section~\ref{hubs} gives $\defi_s(n)\le 2s\sqrt n$. Take $D=\defi_s(n)$ in \eqref{fixedfinite}. The linear term is at most $2(Ms^3+2s)\sqrt n=O(n^{3/4})$. Dividing by $n$ gives $\liminf\defi_s(n)/(2s\sqrt n)\ge\sqrt{b/(b+1)}$. Letting $b$ tend to infinity proves the result. \hfill$\square$

\clearpage
\section{An upper bound on \texorpdfstring{$k_c(n)$}{the threshold}}\label{up}

\begin{thm}\label{finiteupper}
Suppose that every maximal clique of $G$ has at least $h+2$ vertices, where $h$ is a nonnegative integer. Set $t=\tC(G)$ and $r=n-t$. Then
\begin{equation}\label{stronger}
          (r+h)\bigl(r(r+1)-nh\bigr)\ \ge\ 2t h^2.
\end{equation}
\end{thm}

\noindent\emph{Proof.}
Call a set of vertices free if it contains no maximal clique of $G$. A set is free if and only if its complement is a transversal, so the largest free sets have size $r$. The open neighbourhood of a vertex is free, since the vertex can be added to any clique in its neighbourhood. Thus every degree is at most $r$.

If $A$ is an inclusion-maximal free set, adding any $y\notin A$ gives a set containing a maximal clique of $G$. This clique must contain $y$. We call it a private clique for $y$ with respect to $A$.

We may suppose $h>0$, as otherwise \eqref{stronger} is immediate. Then $r,t>0$. Choose a free set $A$ of size $r$. For each of the $t$ vertices outside $A$, choose $h+1$ of its neighbours in $A$ belonging to one private clique. Some $x\in A$ is chosen at least $t(h+1)/r$ times. Let $B$ be the set of vertices for which $x$ was chosen, and put $p=|B|$.

Extend $N(x)$ to an inclusion-maximal free set $U$. It contains $B$. For each $y\in B$, the other $h$ vertices chosen with $x$ for $y$ belong to $N(x)$ and form a clique $P_y$. They lie in $U\setminus B$ since they belong to $A$ and $B$ is disjoint from $A$.

As $|U|\le r$, we can choose a set $W$ of $t$ vertices outside $U$. For each $w\in W$ choose $h$ of its neighbours in $U$ belonging to a private clique for $w$ with respect to $U$. Denote this set by $Q_w$. Put
\[
 a_v=|\{w\in W:v\in Q_w\}|,\quad z_w=|B\cap Q_w|,\qquad
 Z=\sum_{v\in B}a_v=\sum_{w\in W}z_w .
\]
We count the incidences with $U\setminus B$ and $B$ separately. We claim that
\begin{align}
 th-Z+ph&\le (r-p)(r+1-h),\label{left}\\
 \sum_{v\in B}a_v^2+\sum_{w\in W}z_w^2 &\le (r+1-h)Z.\label{right}
\end{align}

For \eqref{left}, take $v\in U\setminus B$ and put $b_v=|\{y\in B:v\in P_y\}|$. The $a_v$ vertices in $W$ and the $b_v$ vertices in $B$ counted at $v$ are distinct neighbours of $v$. If $b_v>0$, any $P_y$ containing $v$ gives $h-1$ further neighbours in $U\setminus B$. If $b_v=0$ and $a_v>0$, any $Q_w$ containing $v$ gives $h-1$ further neighbours in $U$. Since every degree is at most $r$ and $r\ge h+1$, we have $a_v+b_v\le r+1-h$ in all cases. Summing over $U\setminus B$ gives \eqref{left}, since $\sum_{v\in U\setminus B}a_v=th-Z$ and $\sum_{v\in U\setminus B}b_v=ph$.

For \eqref{right}, consider an incidence $v\in B\cap Q_w$. We can count $h$ neighbours of $v$ in $P_v$, another $z_w-1$ in $B\cap Q_w$ and $a_v$ in $W$. These three sets are disjoint. Thus $a_v+z_w\le r+1-h$. Summing over incidences gives \eqref{right}, as $a_v$ occurs $a_v$ times and $z_w$ occurs $z_w$ times.

Applying Cauchy--Schwarz to each sum in \eqref{right} gives
\[
 (1/p+1/t)Z^2\le(r+1-h)Z,\qquad
 Z\le \frac{(r+1-h)pt}{p+t}.
\]
The second inequality also holds when $Z=0$. Substitute in \eqref{left} to obtain
\[
 r(r+1)-nh\ge p(r+1)-Z
 \ge \frac p{t+p}\big((r+1)p+th\big)
 \ge \frac{h}{r+h}\,2th .
\]
For the last inequality we used $rp\ge t(h+1)\ge th$, whence $p/(t+p)\ge h/(r+h)$ and $(r+1)p+th\ge2th$. This proves \eqref{stronger}. \hfill$\square$

\markit{Proof of the upper bound in Theorem~\ref{prop}.}
Suppose $\tC(G)\ge (1-c)n$ and $q(G)\ge a+3$, where $a$ is a nonnegative integer. As before, let $t=\tC(G)$ and $r=n-t$. Apply \eqref{stronger} with $h=a+1$ and divide by $r+h$. Since $r(r+1)-n(a+1)=r^2-na-t$ and $x^2/(r+x)$ is increasing for $x\ge0$, we obtain
\[
                r^2-na\ge \frac{2ta^2}{r+a}.
\]
We have $r\le cn$ and $t\ge(1-c)n$. Replacing $r$ and $t$ by these bounds and writing $x=a/n$ gives
\[
                (3-2c)x^2+c(1-c)x\le c^3.
\]
The positive root of the corresponding equation is $U(c)$. At $x=c^2$ the left side exceeds the right side by $2c^4(1-c)$. Thus $a\le U(c)n$ and $U(c)<c^2$. Taking $a=\fl{U(c)n}+1$ rules out a counterexample with $q(G)\ge\fl{U(c)n}+4$. \hfill$\square$

The last column gives $U(c)$ rounded up to five decimal places. The middle column gives the coefficient in \cite[Theorem~2]{egt}.
\begin{center}
\small\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}rrr@{}}
\toprule
$c$ & $c^2$ & $U(c)$\\
\midrule
$1/4$ & $0.06250$ & $0.05000$\\
$1/3$ & $0.11111\ldots$ & $0.08707$\\
$1/2$ & $0.25000$ & $0.19520$\\
$3/4$ & $0.56250$ & $0.47151$\\
\bottomrule
\end{tabular}
\end{center}
For $c=1/2$, 21ybv \cite{ybv} reports that $q(G)\ge0.162n$ implies $\tC(G)<n/2$ for all large~$n$.

\section{The construction for the lower bound on \texorpdfstring{$k_c(n)$}{the threshold}}\label{lowersection}
To bound $k_c(n)$ from below we seek a graph with $q(G)$ large in which every set of at least $cn$ vertices contains a maximal clique. As in \cite[Sections~15--17]{vone}, we divide the vertices into groups indexed by points and put a graph on the groups along each line. We permute the vertices within the groups independently \cite[Section~3]{ybv}. Following Davis \cite{dav}, we give half the copies of each vertex label $0$ and the other half label $1$.

When $c$ is small, a set of $\cl{cn}$ vertices may miss many groups altogether. We therefore place copies of each vertex of $H$ in several groups. The probability of missing all its copies depends on how many vertices the set contains in each of these groups. We bound it in terms of their \emph{sum}. Lemma~\ref{balance} will allow us to control these sums for all sets at once.

Fix $s_0,\lambda$ as in Section~\ref{prior}. Choose $m_0\ge1$ so that $H$ exists for every $m\ge m_0$ and $\lambda m_0\ge2$. Put $R=2s_0$ and $\eta=\lambda/R$.

\begin{thm}\label{master}
Let $0<\rho<1/2$. Choose positive integers $u,d$ and a real number $B>0$ satisfying
\[
  4RB\le d,\quad \eta B\ge1,\quad
  e^{-\eta B/2}\le\rho/16,\quad
  8(R+1)d\le \eta B\rho Ru .
\]
Put $k=Ru$. Choose integers $b,\ell\ge2$ with
\[
 k(\ell b^2+1)\le b^\ell,\qquad
 M_0=(db)^\ell\ge 1/\rho,\qquad N_0=kM_0 .
\]
For every $n\ge m_0N_0$ there is an $n$-vertex graph $G$ with
\begin{equation}\label{lower}
      q(G)\ge\lambda n/(2N_0),\qquad \tC(G)>(1-2\rho)n .
\end{equation}
\end{thm}

We first construct a graph on $Nm$ vertices, where $N=kM$ and $M$ is any integer at least $M_0$. Choosing $M$ after $m$ will leave fewer than $km$ vertices to add to reach order $n$.

\clearpage
\section{The lines}\label{lines}
The lines are obtained by taking the dual of a family of arithmetic progressions modulo $M$. For three terms see Ruzsa and Szemer\'edi \cite{rs}, and for an arbitrary number of terms see Erd\H os, Frankl and R\"odl \cite[Section~5]{efr}. We give the details to keep track of $d$ and the permissible values of $M$.

Partition $\{0,\ldots,b-1\}^\ell$ according to the sum of the squares of the coordinates, as in Behrend's construction \cite{beh}. Some class contains at least $b^\ell/(\ell b^2+1)$ vectors. Choose $k$ of them and let $S$ be the set of integers obtained by reading their coordinates as digits to base $db$.

For $M\ge M_0$ the points are the elements of $S\times\Z/M\Z$. For each $0\le i<d$ and $a\in\Z/M\Z$ take the line
\[
                 \{(x,a+ix):x\in S\}.
\]
There are $J=dM$ lines, each with $k$ points. A point $(x,y)$ lies on just one line in each direction $i$, namely the line with $a=y-ix$. In the dual description this point corresponds to the progression $(y,y-x,\ldots,y-(d-1)x)$, with its terms in $d$ different copies of $\Z/M\Z$.

Distinct lines meet in at most one point. Parallel lines are disjoint. For $0<j-i<d$ the digits of $(j-i)x$ are obtained by multiplying the digits of $x$ by $j-i$, without carrying. Hence $0\le(j-i)x<M_0\le M$. Thus the difference of the intercepts determines $(j-i)x$ as an integer, and hence determines $x$.

Three distinct lines cannot have three different pairwise intersections. Otherwise, order their directions as $i<j<h$. Let $x,y,z$ be the first coordinates of the intersections of the pairs $(i,j)$, $(j,h)$ and $(i,h)$, respectively. Subtracting the intercepts gives
\[
             (j-i)x+(h-j)y=(h-i)z\pmod M .
\]
Again neither side involves a carry, since the sum of the two coefficients on the left is $h-i<d$. Both sides lie in $[0,M_0)$, so equality holds in the integers and in every digit. The vector for $z$ is a convex combination of those for $x$ and $y$ with both coefficients positive. All three have the same squared norm. Strict convexity gives $x=y=z$, and the three points coincide.

\section{Assigning classes and labels to the groups}\label{assign}
Replace each point by a group of $m$ vertices. On each line we assign to every group a class of $H$ and a label, either $0$ or $1$. Call this pair a \emph{role}. There are $R=2s_0$ roles. A group may have different roles on different lines.

We shall use the two intersection properties of Section~\ref{lines}, the fact that each line has $Ru$ points and each point lies on $d$ lines, and the inequality
\begin{equation}\label{cost}
                  (R+1)J\le \eta B\rho N/8.
\end{equation}
This follows from the last inequality on $d$ in Theorem~\ref{master}, since $J=dM$ and $N=RuM$.

Partition each line into $u$ sets of $R$ points, called packets. Assign the $R$ roles bijectively to the points of each packet. Identify the roles with $\Z/s_0\Z\times\Z/2\Z$. In each packet translate all the roles by the same uniformly chosen group element, independently from packet to packet and from line to line. Write $p(e,j,i)$ for the point with role $j$ in packet $i$ of line $e$.

\begin{lem}\label{balance}
The assignment can be chosen so that for every subset $S'$ of the points and every choice of one role $\gamma(e)$ on each line,
\begin{equation}\label{balanced}
 \sum_{e,i}{\bf1}_{S'}(p(e,\gamma(e),i))
       \ \ge\ B|S'|-\tfrac14 B\rho N.
\end{equation}
\end{lem}

\noindent\emph{Proof.}
Fix $S'$ and $\gamma$, and denote the sum on the left by $X$. Each packet contributes an independent indicator with mean equal to the fraction of its points in $S'$. As each point occurs $d$ times, the sum of the means is $d|S'|/R$. For an indicator $Y$ with mean $a$ we have $\E e^{-Y}=1-(1-e^{-1})a\le e^{-a/2}$. Multiplication over the packets gives $\E e^{-X}\le e^{-d|S'|/(2R)}\le e^{-2B|S'|}$.

If \eqref{balanced} fails, then $e^{-X}>e^{-B|S'|+B\rho N/4}$. Markov's inequality, summed over all $S'$ and the $R^J$ choices of $\gamma$, bounds the probability of any failure by
\[
  R^J e^{-B\rho N/4}\sum_{S'}e^{-B|S'|}
    = R^J e^{-B\rho N/4}(1+e^{-B})^N<1.
\]
Indeed $J\log R\le B\rho N/8$ by \eqref{cost} and $\eta<1$, while $e^{-B}\le \rho/16$ and $B\ge1$. \hfill$\square$

Fix an assignment satisfying the lemma. Number the vertices of each group from $1$ to $m$. For a set $W$ of vertices let $W_p$ consist of the indices of its vertices in the group at $p$. For each index $a$ apply \eqref{balanced} to $S'=\{p:a\in W_p\}$. Adding the $m$ inequalities gives, for every choice of $\gamma$,
\begin{equation}\label{weighted}
 \sum_{e,i}|W_{p(e,\gamma(e),i)}|
          \ \ge\ B|W|-\tfrac14 B\rho Nm .
\end{equation}

\section{The graph on the groups}\label{assembly}
\markit{The graph on one line.}
Take $m\ge m_0$. We describe the complement first. Replace each vertex of $H$ by a clique of $2u$ copies, one for each choice of a label and a packet. Two copies of different vertices are adjacent precisely when the original vertices are adjacent. Every maximal independent set projects to a maximal independent set of $H$ and contains one copy of each vertex in its projection. Conversely, any such choice is maximal, since a further copy would either duplicate a chosen vertex or extend the set in $H$.

Take the complement to obtain the graph on the line. The copies belonging to a fixed class, label and packet form a clique of size $m$. Assign these $m$ copies to the group with that role in that packet by a uniform random bijection. Choose the bijections independently for every incidence of a line with a point. In particular, two lines through the same point use independent bijections there.

\markit{Maximal cliques.}
Take the union of the graphs on the lines. Two lines meet in at most one point. If they meet, both give all the edges within the common group, so each line induces the prescribed graph. A clique meeting two groups lies on a unique line. Indeed, an edge between the groups determines their line. If the clique met a group off that line, the three groups would give three lines with distinct pairwise intersections.

Thus a maximal clique in the graph on a line is maximal in the whole graph if it meets at least two groups. Conversely, a maximal clique in the whole graph either consists of one entire group or is maximal on a line. Its size is at least $\lambda m$ in either case.

\markit{The probability that a line fails.}
Fix a set $W$ of vertices. A line fails if $W$ contains no maximal clique of its graph meeting at least two groups. On this line call a vertex of $H$ bad if, for at least one label, none of its $u$ copies with that label lies in $W$. If fewer than $\lambda m$ vertices are bad, they cannot meet all maximal independent sets of $H$. Choose one avoiding them. It contains at least two vertices since $\lambda m\ge2$. For two of them choose copies in $W$ with different labels. For each of the others choose any copy in $W$. These copies form a maximal clique on the line, and the two labels ensure that the clique meets at least two groups.

\newpage
\noindent If line $e$ fails, at least $\lambda m$ vertices are bad. Since $R\eta=\lambda$, some role $j$ accounts for at least $\eta m$ of them. These vertices belong to the same class and have no copy in $W$ with the label of $j$. Fix $a\ge\eta m$ vertices in that class. In packet $i$, at the point $p=p(e,j,i)$, the probability of missing all $a$ is
\[
        \binom{m-|W_p|}{a}\Big/\binom m a
          \le (1-|W_p|/m)^a\le e^{-\eta |W_p|}.
\]
There are at most $R2^m\le e^{(R+1)m}$ choices of the role and the set of vertices. Multiplying over packets and summing over these choices, we bound the probability that line $e$ fails by
\[
 \exp\left((R+1)m-\eta\min_j\sum_i |W_{p(e,j,i)}|\right).
\]

For each line let $\gamma(e)$ be a role attaining the minimum in this expression. The events of failure on the different lines are independent for fixed $W$. Thus by \eqref{weighted} and \eqref{cost} the probability that all lines fail is at most
\[
 \exp\bigl((R+1)mJ-\eta B|W|+\tfrac14\eta B\rho Nm\bigr)
 \le \exp\bigl(-\eta B|W|+\tfrac38\eta B\rho Nm\bigr).
\]
For $|W|\ge \rho Nm$, this is at most $\exp(-\eta B|W|/2-\eta B\rho Nm/8)$. Summing over all such $W$ and using the binomial theorem gives an upper bound of
\[
          \exp(-\eta B\rho Nm/8)(1+e^{-\eta B/2})^{Nm}<1.
\]
Here we used $e^{-\eta B/2}\le\rho/16$, $\eta B\ge1$ and $\log(1+x)\le x$ for $x\ge0$. We can therefore choose the bijections so that every set of at least $\rho Nm$ vertices contains a maximal clique meeting at least two groups. The complement of a transversal contains no such clique, so $\tC>(1-\rho)Nm$.

\markit{Obtaining every order.}
Given $n\ge m_0N_0$, take
\[
            m=\fl{n/N_0},\quad M=\fl{n/(km)},\quad N=kM .
\]
We have $m\ge m_0$ and $mN_0\le n<(m+1)N_0\le 2mN_0$. Thus $M\ge M_0$ and $m\ge n/(2N_0)$. Since $M\ge1/\rho$, the number of vertices still to be added satisfies $0\le n-Nm<km\le \rho Nm$.

Replace one vertex by a clique of $n-Nm+1$ copies with the same external neighbours. A maximal clique contains all or none of the copies, so $q(G)$ cannot decrease. Identifying copies in a transversal, or choosing one representative in the other direction, shows that $\tC$ is unchanged. Since $n\le(1+\rho)Nm$, we obtain $q(G)\ge\lambda n/(2N_0)$ and $\tC(G)>(1-\rho)Nm\ge(1-2\rho)n$. This proves Theorem~\ref{master}. \hfill$\square$

\section{Choice of the parameters}\label{parameters}
To complete the proof of Theorem~\ref{prop}, write $c=e^{-L}$, put $\rho=c/2$ and let $L$ be sufficiently large. Since $N_0$ occurs in the denominator of the bound for $q(G)$, we want to keep it small. We will take the number of points on each line to be of order $e^L$ and the number of lines through each point to be of order $L$.

Fix the constants
\[
             D_0=16R/\eta+1,\qquad K_0=4(R+1)D_0,\qquad C=\log D_0.
\]
Take $B=4L/\eta$, $d=\cl{4RB}$ and $u=\cl{K_0 e^L}$. Then $d\le D_0 L$, $\eta B=4L$, $e^{-2L}\le\rho/16$ and
\[
     \eta B\rho Ru\ge 2LRK_0\ge 8(R+1)d.
\]
In particular $k=Ru\le L e^L$ for large $L$.

\newpage
\noindent It remains to choose the dimension $\ell$ and the number $b$ of possible digits in Section~\ref{lines}. Put $Z=\log L$, $Y=\sqrt{2L/Z}$ and $X=\sqrt{2LZ}$. Then $YZ=X$ and $YX=2L$. Take
\[
       t=\cl Y,\qquad \ell=t+2,\qquad
       v=(L+3Z)/t,\qquad b=\cl{e^v}.
\]
As $Y=O(\sqrt L)$, we have $\ell+1\le L^2$ for large $L$. Hence $b^t\ge e^L L^3\ge k(\ell+1)$, which gives $b^\ell\ge k(\ell b^2+1)$. Also $M_0\ge b^t\ge 2e^L=1/\rho$. This verifies the hypotheses on the parameters in Theorem~\ref{master}.

Since $\log b\le v+1$, $2v\le X+6Z$ and $\ell\le Y+3$, we get
\begin{align*}
 \log(LN_0)&\le L+2Z+\ell(C+Z+v+1)\\
            &\le 2L+2X+14Z+(C+1)(Y+3).
\end{align*}
For the second inequality use $\ell v=L+3Z+2v$ and $\ell Z\le X+3Z$. The two terms of order $X$ come from $2v$ and $\ell Z$. Since $Y/X=1/Z$ and $Z/X=1/Y$, the last two terms on the right are $o(X)$. Thus $LN_0\le T_\varepsilon(L)$ for every fixed $\varepsilon>0$ and all sufficiently large $L$.

Take $L\ge\max\{m_0,2/\lambda\}$ as well. If $n\ge T_\varepsilon(L)$ then $n\ge m_0N_0$, and the graph in \eqref{lower} gives
\[
    k_c(n)>\lambda n/(2N_0)\ge n/T_\varepsilon(L).
\]
The first inequality is strict because this graph is a counterexample at every integer threshold up to and including $q(G)$.

Finally, given any fixed $c\in(0,1)$, choose $0<c'<c$ small enough for the preceding argument to apply. A transversal of size less than $(1-c)n$ also has size less than $(1-c')n$. Thus $k_c(n)\ge k_{c'}(n)$, giving the positive lower limit in Theorem~\ref{prop}. \hfill$\square$

\begin{cor}\label{moving}
For every fixed $0<\theta<1/2$, if $c=n^{-\theta}$, then
\[
                      k_c(n)=n^{1-2\theta+o(1)} .
\]
More generally, along any sequence with $c\downarrow0$ and $n\ge T_\varepsilon(L)$ for some fixed $\varepsilon>0$, one has $k_c(n)=c^{2+o(1)}n$. Both the lower and upper limiting coefficients in Theorem~\ref{prop} are also $c^{2+o(1)}$ as $c\downarrow0$.
\end{cor}

\noindent\emph{Proof.}
Fix $\varepsilon>0$ and let $L=\log(1/c)$ be sufficiently large. Write $X=\sqrt{2L\log L}$. For $n\ge T_\varepsilon(L)\ge e^{2L}$ we have $k_c(n)\le c^2n+4\le5c^2n$. Together with the lower bound this gives
\[
      2L-\log 5\le\log(n/k_c(n))\le 2L+(2+\varepsilon)X .
\]
Since $X=o(L)$, division by $L$ proves the general assertion. For fixed large $L$ the inequalities hold for all sufficiently large $n$. Passing to the lower and upper limits gives the same bounds for the negative logarithms of the two limiting coefficients. Finally, if $L=\theta\log n$, then $\log T_\varepsilon(L)=(2\theta+o(1))\log n<\log n$ for large $n$. Hence $\log k_c(n)=(1-2\theta+o(1))\log n$. \hfill$\square$

\clearpage
\section{Concluding remarks}
For fixed $0<c<1$, does $k_c(n)/n$ have a limit as $n\to\infty$? Theorem~\ref{prop} leaves this open. As $c$ tends to zero, Corollary~\ref{moving} determines the exponent of $c$ in both limiting coefficients. Is there an absolute constant $a>0$ such that, for every sufficiently small $c$, we have $k_c(n)\ge ac^2n$ for all sufficiently large $n$? The factor lost in Theorem~\ref{prop} is $\exp((2+\varepsilon)\sqrt{2L\log L})$.

For fixed $s>1$, what is the second term of $\defi_s(n)$? The construction in Section~\ref{hubs} gives the upper bound $s\cl{2\sqrt n}-s(s+1)$, but the lower bound in Section~\ref{prices} does not determine the size of the error term.

\markit{Formal proof.}
The Lean proofs use the definitions of $q(G)\ge k$ and $k_c(n)$ in Formal Conjectures \cite{fc}. The lemma \fn{base\_exists} gives the graphs $H$ of Section~\ref{prior} using Hong's formalization \cite{hong} of Davis's multipartite construction \cite{dav}. Davis adapts the induced matchings of Fischer et al.\ \cite[Theorem~16]{fln} and the construction with several labels in \cite[Theorem~9.3(b)]{ybv}. Theorem~\ref{prop} requires no additional existence assumption.

The proofs concerning cliques on a line are adapted from \cite{part}. We use the finite probability lemmas of OpenAI \cite{oai} included in \cite{hong} and the definitions of Dillies and Mehta \cite{ml} for Behrend's construction. The theorem names in the table belong to the namespace \fn{CliqueFrontier} in the accompanying files.

\begin{center}
\small\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean theorem\\
\midrule
Theorem~\ref{fixed} & \fn{deficit\_limit}, \fn{deficit\_uniform}\\
Integer threshold and construction & \fn{fixed\_threshold\_iff}, \fn{ceiling\_hubs}\\
Theorem~\ref{prop}, upper bound & \fn{threshold\_upper}, \fn{upper\_root}\\
Theorem~\ref{prop}, fixed $c$ & \fn{coefficients}, \fn{coefficient\_lower}\\
Theorem~\ref{prop}, uniform estimate & \fn{quantitative}\\
Theorem~\ref{price} & \fn{finite\_deficit}\\
Theorem~\ref{finiteupper} & \fn{finite\_upper}\\
Theorem~\ref{master} and the existence of $H$ & \fn{finite\_lower}, \fn{base\_exists}\\
Lemma~\ref{balance} & \fn{balance}\\
Corollary~\ref{moving} & \fn{moving\_density}, \fn{density\_limit},\\
 & \fn{coefficient\_exponent}\\
\bottomrule
\end{tabular}
\end{center}

\noindent For the construction in Section~\ref{hubs}, Lean proves the inequality $\tC>s$ needed for Theorem~\ref{fixed}. The additional observation that $\tC=s+1$ when a leaf is present and $q\ge2$ is proved only in the text. The asymptotic statements in Corollary~\ref{moving} are expressed in Lean as limits of ratios of logarithms.

\markit{Verification.}
All 28 modules were checked with Lean 4.34.1. The 344 theorem declarations and 20 named results examined by the verification script use only \fn{propext}, \fn{Classical.choice} and \fn{Quot.sound}. The Lean kernel replayed the proofs module by module. A separate replay started from an empty environment and checked the imported proofs as well.

As a separate check on \eqref{stronger}, we enumerated all $2\,131\,019$ labelled graphs on one to seven vertices. The $1\,915\,547$ with $q\ge2$ all satisfy \eqref{stronger} for $h=q-2$. We also checked eight instances of the construction in Section~\ref{hubs}, the weight inequality for small integers and the intersection conditions in a four-dimensional example of Section~\ref{lines}. None of these computations is used in the proofs.

\markit{Use of AI tools.}
The research, the programs and a draft of this paper were developed with the assistance of AI models. The main AI contributions to the proof came from GPT-6.2 Astra and GPT-6.3 Astra. The author is responsible for the content.
\clearpage
\begingroup
\renewcommand{\refname}{References}
\phantomsection
\pdfbookmark[1]{References}{refs}
\fontsize{10.3}{12.55}\selectfont

\endgroup
\thispagestyle{contact}
\end{document}